\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{89dc56539daab4bad93a3908f4b9e5e707f78164fac5375cb033b29042ea0cfb}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}

\title{Cross-polytopes in higher dimensions: strict one-site local minima of Gaussian quantisation distortion improved by a two-site move}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Cross-polytopes in higher dimensions and Gaussian distortion}

\hypersetup{
  pdftitle={Cross-polytopes in higher dimensions: strict one-site local minima of Gaussian quantisation distortion improved by a two-site move},
  pdfauthor={Yifeng Li},
  pdfsubject={Let D be the quantisation distortion of the standard Gaussian measure on R\textasciicircum d, and let A = \{+-m e\_i : i <= n\} be the cross-polytope of radius m = E max\_\{i <= n\} |G\_i| for a standard Gaussian vector G. We prove that for every n >= 2 there are c, C, s\_0 > 0 such that for every d >= n+1 and every 0 < s < s\_0, the least distortion reached by moving the site m e\_1 to distance s exceeds D(A) by at least c s\textasciicircum\{n+1\} and at most C s\textasciicircum\{n+1\}, while an explicit move of two sites by s lowers D by at least c s\textasciicircum 2. The statement is proved in Lean 4.},
  pdfkeywords={Gaussian quantisation, k-means, cross-polytope, local minima, quantisation distortion, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $D$ be the quantisation distortion of the standard Gaussian measure on $\R^d$, and let
$A=\{\pm me_i : i\le n\}$ be the cross-polytope of radius $m=\mathbb E\max_{i\le n}\lvert G_i\rvert$ for a standard Gaussian vector $G$.
We prove that for every $n\ge2$ there are $c,C,s_0>0$ such that for every $d\ge n+1$ and every
$0<s<s_0$, the least distortion reached by moving the site $me_1$ to distance $s$ exceeds $D(A)$ by
at least $cs^{n+1}$ and at most $Cs^{n+1}$, while an explicit move of two sites by $s$ lowers $D$ by
at least $cs^2$. The statement is proved in Lean~4.
\end{abstract}

\keywords{Gaussian quantisation, $k$-means, cross-polytope, local minima, quantisation distortion,
formal verification}

This note registers the theorem of batch \texttt{B0071} of \cite{clarelab2026math}. It concerns
the cross-polytope as a codebook for the standard Gaussian source. The theorem below states exactly
what its Lean statement states.

\section{Statements}\label{sec:statements}

Let $d\in\N$. We write $\R^d$ for the Euclidean space with the norm $\lVert\cdot\rVert$, $e_1,\dots,e_d$ for
its standard basis, $x_i$ for the $i$th coordinate of $x\in\R^d$ and $\gamma_d$ for the standard
Gaussian measure on $\R^d$. The \emph{distortion} of a finite nonempty set $B\subset\R^d$ is
\[
  D_d(B)=\int_{\R^d}\min_{b\in B}\lVert x-b\rVert^2\,d\gamma_d(x).
\]
For $n\le d$ let
\[
  m_{n,d}=\int_{\R^d}\max_{1\le i\le n}\lvert x_i\rvert\,d\gamma_d(x)
  \quad\text{and}\quad
  A_{n,d}=\{\,m_{n,d}\,e_i,\ -m_{n,d}\,e_i : 1\le i\le n\,\}.
\]

\begin{theorem}[Cross-polytopes in dimension above $n$: strict local minimum under the motion of one site, improved by a two-site move]\label{thm:main}
Let $n\ge2$. There are real numbers $c,C,s_0>0$ such that for every $d\ge n+1$, with $m=m_{n,d}$,
$A=A_{n,d}$, $p_1=me_1$ and $p_2=me_2$, and for every real $s$ with $0<s<s_0$, the following hold.
\begin{enumerate}
\item There is $y_0\in\R^d$ with $\lVert y_0-p_1\rVert=s$ at which the function
  $y\mapsto D_d\bigl((A\setminus\{p_1\})\cup\{y\}\bigr)$ attains its minimum over the sphere
  $\{y\in\R^d:\lVert y-p_1\rVert=s\}$, and
  \[
    cs^{n+1}\le D_d\bigl((A\setminus\{p_1\})\cup\{y_0\}\bigr)-D_d(A)\le Cs^{n+1}.
  \]
\item One has
  \[
    cs^2\le D_d(A)-D_d\bigl((A\setminus\{p_1,p_2\})\cup\{p_1+se_{n+1},\,p_2-se_{n+1}\}\bigr).
  \]
\end{enumerate}
\end{theorem}

\section{Earlier work}\label{sec:earlier}

Nunley \cite[p.~4]{NunleyPairwise} takes the four sites $(\pm a,\pm a,0)$ in $\R^3$ with
$a=\sqrt{2/\pi}$, shows that moving two adjacent sites in opposite directions along the third axis
lowers the distortion for every sufficiently small nonzero step, and states that this calculation
leaves one-site local minimality open. Theorem~3 of the same work, on p.~4, gives, for distinct
centroidal sites that fail its two-site tests and every unit vector $u$ perpendicular to all sites,
a motion of at most two sites along $u$ that lowers the distortion by more than $ct^2$ for some
$c>0$ and every sufficiently small step $t\ne0$. For sixteen sites in $\R^8$, Gou and Long
\cite[Theorem~18, p.~14]{GLSixteen} prove with validated computation that their cross-polytope is a
strict local minimiser of the distortion among all sixteen-point codebooks modulo rotations, and
\cite[Proposition~19, p.~16]{GLSixteen} gives a negative eigenvalue of the Hessian of this code
embedded in $\R^p$ for every $p\ge9$. New are, for every $n\ge2$ and every $d\ge n+1$ with constants
independent of $d$, the strict local minimality under moves of the site $me_1$ with growth of order
$s^{n+1}$ from both sides, and the explicit two-site move of (b).

\section{Lean}\label{sec:lean}

{\raggedright The formal proof is in the directory \path{batches/B0071} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0071}{\texttt{\rev}}. The file
\path{batches/B0071/B0071/Statements/Main.lean} defines $D_d$, $m_{n,d}$ and $A_{n,d}$ as
\texttt{B0071.distortion}, \texttt{B0071.crossRadius} and \texttt{B0071.crossPolytope}, and the
statement of \cref{thm:main} as the proposition
\texttt{B0071.Statements.CrossPolytopeLocalMinimum}. The file \path{batches/B0071/B0071/Verify.lean}
proves it as the theorem \texttt{B0071.R0151} and prints its axioms, which are \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The batch is built with Lean~4 version~4.36.0
and Mathlib at commit \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}